\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An improved upper bound on the size of sorting networks},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\lgx}{\log_2}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\bits}{\{0,1\}}

\title{An improved upper bound on the size of sorting networks}
\author{}
\date{\vspace{-1.5em}December 2026}

\newcommand{\eps}{\varepsilon}
\newcommand{\kk}{k_{\ast}}
\newcommand{\whB}{\widehat B}
\newcommand{\xx}{\mathsf x}
\newcommand{\dd}{\mathrm d}
\begin{document}
\maketitle

\begin{abstract}
For every positive integer $n$ there is a sorting network of size
at most $6.67\,n\lgx n+O(n)$. We count binary inputs with a common
image through the first three layers of a subtree. Random preferences
account for conflicts between reversals at the second layer.
A choice of representative restricts the third layer. We use the resulting
inequality to construct a tree with unequal branch lengths fixed in
advance. Its gate count is half the sum of the path lengths over
the wires. A finite interval calculation certifies the potential
inequalities. We give the transfer to unrestricted input widths,
including the cost of padding.
\end{abstract}

\section{Introduction}

A sorting network on $n$ wires is a fixed list of comparators $(i,j)$
with $1\le i<j\le n$. Each places the smaller key on $i$ and the larger
on $j$. The list must sort every input from a totally ordered set into
nondecreasing order. Write $S(n)$ for the minimum length of such a
list. We impose no depth restriction.

\begin{theorem}\label{th:main}
There is a constant $C$ such that for every integer $n\ge1$,
\[
                         S(n)\le 6.67\,n\lgx n+Cn .
\]
\end{theorem}

Ajtai, Koml\'os and Szemer\'edi~\cite{AKS} proved the $O(n\lgx n)$
size bound in 1983. Our starting point is the method of
Totomanov~\cite{Budget,Image}. Compare disjoint pairs of bits. Both
orders of a mixed pair give the same outputs. Thus to bound the
probability that some input produces a particular bad split pattern,
one can count its witnesses with a discount. Totomanov uses this
observation at the first layer of each subtree. We take account of
two further layers.

\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Construction & Year & Coefficient of $n\lgx n$\\
\midrule
Entropy budgets in subtrees~\cite{Budget} & 2026 & 7.324475\\
First-layer image collisions~\cite{Image} & 2026 & 6.927805\\
Theorem~\ref{th:main} & 2026 & 6.67\\
\bottomrule
\end{tabular}
\end{center}
The entries are upper bounds with a linear additive term.
The threshold in our construction is extremely large. The result
concerns the asymptotic count, with no assertion of optimality
or practical savings at specific input widths.

\subsection{The two costs}

A cover of a family of binary words consists of centers such that
each word lies within a specified distance of a center. First use
Hamming distance. We temporarily allow arbitrary fixed permutations
of wires between comparisons. Section~\ref{sec:wiring} explains
how to remove them. Define
\[
 \ell=\ln 2,\qquad Q=2^{42},\qquad
 \rho=\frac{4096270151698}{Q},\qquad
 \kk=\frac{\ell}{-\ln\rho},\qquad \gamma=1-\frac1{2\ell}.
\]
All logarithms other than $\lgx$ are natural.

\begin{proposition}[Compression]\label{pr:comp}
For every $k>\kk$ and every sufficiently large integer $R$, on
$r=2^{38R}$ wires there is a fixed network of size at most
$r\lceil kR\rceil/2$ whose binary image has a cover of radius at most
$r2^{-R}$ with natural logarithm of the number of centers at most
$r2^{-R}$.
\end{proposition}

\begin{proposition}[Transfer]\label{pr:transfer}
If Proposition~\ref{pr:comp} holds with any power-of-two width
$r=r(R)$, then for every $\eps>0$,
\[
 S(n)\le\left(\frac{\kk}2+\frac1{2\gamma}+\eps\right)n\lgx n+
                   O_\eps(n)
\]
for all positive $n$.
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{th:main}]
Rational bounds on the logarithms give
\[
 \frac{\kk}2\le4.875575498847,\qquad
 \frac1{2\gamma}\le1.794349724782,\qquad
 \frac{\kk}2+\frac1{2\gamma}\le6.669925223628 .
\]
The final inequality uses the unrounded bounds. Take for instance
$\eps=1/20000$. For $0<z<1$ use the first 14 terms of
$2\sum_{j\ge0} z^{2j+1}/(2j+1)$ for $\ln((1+z)/(1-z))$, with
remainder at most $2z^{29}/(29(1-z^2))$. Take $z=1/3$ and
$z=(1-\rho)/(1+\rho)$. The script \file{verify/constants.py}
performs these comparisons.
\end{proof}

\head{Roadmap.}
Sections~\ref{sec:splits}--\ref{sec:three} prove a simultaneous
bound on all split profiles. Sections~\ref{sec:potential}
and~\ref{sec:stop} turn it into Proposition~\ref{pr:comp}. The key
is to adjust the cost of a low or high exit by its recent history.
The stopping rule is a function of positions in the tree alone.
Appendix~\ref{sec:interval} gives the proof of the finite interval
test. Sections~\ref{sec:wiring}--\ref{sec:all} give a self-contained
version of the transfer of \cite{Image}. There a second tree
orders a prescribed family approximately, and a small set of
reserved wires carries errors across long distances.

\section{A tree of random matchings}\label{sec:splits}

Take a complete binary tree of height $D=32R$ and leaf width
$m=2^{6R}$. Each internal node independently permutes its entering
word uniformly, compares successive pairs and sends the minima to
the left child and the maxima to the right child, in pair order.
The root width is $r=2^D m$. We shall fix a single choice of
permutations and later remove some entire subtrees.

At a node of width $n$, let $np$ be the number of ones and $nd$
the number of mixed pairs. Its two child densities are
$p_0=p-d$ and $p_1=p+d$, where $0\le d\le\min(p,1-p)$.
The fractions of pairs of type $11$, mixed and $00$ are
$p_0,2d,1-p_1$. Set $h(x)=-x\ln x$ with $h(0)=0$,
$H(p)=h(p)+h(1-p)$, and
\begin{equation}\label{eq:split}
 \begin{aligned}
 J&=h(p_0)+2h(d)+h(1-p_1),&
 B&=J-2d\ell=h(p_0)+h(2d)+h(1-p_1),\\
 I&=H(p)-J/2,& C&=I+(C_0+C_1)/2 .
 \end{aligned}
\end{equation}
Here and below subscripts denote children or longer paths. Leaves
have $C=d=0$, and missing split parameters are zero. The charge
$C$ is nonnegative. Indeed $2I$ is the relative entropy of
$(p_0,d,d,1-p_1)$ with respect to
$(p^2,p(1-p),p(1-p),(1-p)^2)$, and $x\ln(x/y)\ge x-y$.
Constant inputs can be handled directly.

A profile fixes the entering count and every internal left-child
count in this subtree. These data determine all split parameters.
For a fixed entering word, the probability of a specified split is
at most $(n+1)e^{-nI}$. The multinomial count of the pair types is
at most $\exp(nB/2)$ by the corresponding term in the expansion of
$(p_0+2d+1-p_1)^{n/2}$. The mixed pairs have $2^{nd}$ orders.
Divide by $\binom{n}{np}\ge e^{nH(p)}/(n+1)$, since $np$ is a mode
of the binomial law with parameter $p$ by successive ratios.
Consequently a subtree with $a=n/m$ leaves satisfies
\begin{equation}\label{eq:profile}
 \Pr(\text{specified profile on a given word})
                  \le(r+1)^{a-1}e^{-nC}.
\end{equation}
Expose the independent permutations from top to bottom. At any
node the conditional split probability depends only on its entering
count. By induction the probability of specified deeper counts given
the entering words also depends only on their counts. Thus conditioning
on deeper counts gives no further bias to earlier permutations
once the earlier counts have been fixed.

\section{Compatible reversals at the second layer}\label{sec:two}

Fix the wiring of a subtree. Write $n=2M$ and $y_0\le y_1$ for its
two length-$M$ child words, position by position. Call a position
of type $01$ a \emph{hole}. There are $2Md$ holes. The next layer
defines two matchings on the same positions. An edge in matching
$i$ is mixed if its two bits in $y_i$ differ. Let $X_i$ count such
edges incident to a hole. Each has at most one hole endpoint.

\begin{lemma}\label{le:path}
Fix the four words entering the grandchildren. If realizable, the
sum over their preimages at the subtree root of
\[
                              2^{-nd-X_0-X_1}
\]
is at least one. With only one comparison layer the same holds
for two child words with $X_0=X_1=0$.
\end{lemma}

\begin{proof}
The four words specify the unordered bits on every edge in each
matching. A realization chooses an order for each mixed edge,
subject to $y_0\le y_1$. This is the only constraint, since any
ordered pair of words has a preimage in the first layer.

Consider reversing a single mixed edge while preserving this
constraint. In matching 0 we can move the one to the other endpoint
exactly when its receiving position is a hole. In matching 1 the
same test applies to moving the zero. Thus the number of possible
single reversals at a realization is $X_0+X_1$. Two such reversals may be
incompatible, as in Figure~\ref{fig:hole}.

Independently give each mixed edge a uniformly random preferred
order. Select a realization agreeing with as many preferences as
possible, breaking ties by a fixed rule. Every individually
reversible edge in the selected realization agrees with its
preference. Otherwise reversing that one edge improves the score.
Consequently a particular realization can be selected with
probability at most $2^{-X_0-X_1}$. Summing over realizations
gives at least one.

Each realization has $2^{nd}$ preimages by independently ordering
the first-layer mixed pairs and undoing the fixed permutation.
The factor $2^{-nd}$ cancels this multiplicity. With one layer
only this cancellation is needed.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=2.26cm,y=.83cm,font=\small,
 entry/.style={fill=white,inner sep=2.2pt},
 hole/.style={draw,rounded corners=1.6pt,fill=black!5,inner sep=2.2pt}]
 \node at (.5,.76) {matching 0};
 \node at (1.5,.76) {matching 1};
 \node at (3,.76) {$X_0+X_1$};
 \node at (4,.76) {weight};
 \foreach \j/\a/\b/\c/\pos/\n/\den in
   {0/01/11/00/0/1/2,1/11/01/00/1/2/4,2/11/00/01/2/1/2} {
   \draw[semithick] (0,-\j)--(1,-\j);
   \draw[semithick,densely dashed] (1,-\j)--(2,-\j);
   \foreach \i/\pair in {0/\a,1/\b,2/\c} {
     \ifnum\i=\pos
       \node[hole] at (\i,-\j) {$\pair$};
     \else
       \node[entry] at (\i,-\j) {$\pair$};
     \fi
   }
   \node at (3,-\j) {$\n$};
   \node at (4,-\j) {$1/\den$};
 }
\end{tikzpicture}
\caption{Two mixed edges meet at a position. Each entry gives
$y_0y_1$ and the box marks the hole. In the middle row either
edge can reverse, but reversing both violates the order at the
middle position. The three weights sum to $5/4$.}\label{fig:hole}
\end{figure}

\section{An additional saving at the third layer}\label{sec:three}

\subsection{Representatives}

With three or more layers fix the eight words entering the nodes at
distance three, for fixed permutations. Among all realizations choose
four words entering the third layer that maximize the total number
of third-layer comparisons with ordered input $10$, reading the
pairs after the shuffles. The eight words fix all counts up
to this layer, and all subsequent words. In particular any preimage
of the chosen four words has the same profile. Lemma~\ref{le:path}
still gives at least one unit of weight by summing just over these
preimages.

On the low side put $q=p-d$, $e=d_0$, $D_0=d_{00}$ and $D_1=d_{01}$.
The matching on $y_0$ has $Me$ mixed pairs. It gives two words
of length $N=M/2$, called words $00$ and $01$, of densities
$q-e$ and $q+e$. In a third-layer comparison entering as $01$,
call the first position the target and the second the source.
The following events are forbidden for every counted preimage.
\begin{enumerate}
\item In word $00$ the target is a mixed second-layer pair incident
to a hole. Indeed, fill that hole in $y_0$ and change a one to
zero in the source pair $11$. Its two high exits are unaffected
and the two low exits change from $01$ to $10$.
\item In word $01$ the target is a second-layer $00$ pair with
a hole and the source is mixed. Fill one target hole in $y_0$ and
change the one of the source to zero. The low exits are unaffected
and the high exits change from $01$ to $10$.
\end{enumerate}
In both cases $y_0\le y_1$ still holds, giving a first-layer
preimage, and the third-layer outputs are unchanged. This contradicts
maximality. On the high side complement bits and interchange low
and high, also reversing the order of the two positions within each
third-layer comparison. This still favors the original $10$ over
$01$. We need to be able to make only one reversal at a time.

\subsection{Shuffling marked bits}\label{sec:marks}

We bound the weight of the remaining realizations by a calculation
with four colors. In a shuffled word, each bit is either marked or
unmarked. Condition on the split, with $K$ zeros, $L$ ones and
$s$ mixed pairs. The $A$ marked zeros and $B'$ marked ones occupy
independent uniform subsets of their respective populations.
The orders at mixed pairs are independent fair bits. To see this,
first expose which pairs have each of the three unordered types.
Each assignment of the orientations admits exactly $K!L!$
labelings. Assign the labels within each population uniformly.
As observed after \eqref{eq:profile}, conditioning on further
split counts leaves this distribution unchanged.

\begin{lemma}\label{le:marks}
Put $f=A/K$, $g=B'/L$, with zero for an empty population. Mark
the zeros and ones independently with probabilities $f$ and $g$
respectively, keeping the split fixed. Write $\E'$ for this law,
and $\#_0$ for the resulting number of marked zeros. For every
nonnegative function $G$ of the colored word and $t>0$,
\[
       \E G \le (K+1)(L+1)t^{-A}\E'[t^{\#_0} G] ,
\]
where on the left the two mark counts are fixed at $A,B'$.
\end{lemma}
\begin{proof}
Under the independent law, simultaneous equality of the two
counts to their prescribed values has probability at least
$1/((K+1)(L+1))$, by the binomial mode bound. Conditional on the
equalities we recover the stated fixed-count law, and $t^{\#_0}=t^A$.
Dropping the equalities in the nonnegative numerator proves the
bound.
\end{proof}

Suppose a pair is forbidden precisely when it enters as $01$ with
both positions marked. Put $\theta=sg/(2K)$, taking zero when
$K=0$. The probability of avoiding all forbidden pairs is at most
\begin{equation}\label{eq:avoid}
                   (K+1)(L+1)(1-\theta)^A.
\end{equation}
Indeed, take $t=1/(1-\theta)$ and use the indicator of avoidance
in Lemma~\ref{le:marks}. In the independent calculation each of
the $K-s$ zeros outside mixed pairs contributes $1-f+ft$.
Each mixed pair contributes $1-f+ft(1-g/2)$. The product of
these $K$ factors is at most one by the arithmetic-geometric mean
inequality, since their sum is $K$. Empty products are one.

\subsection{Applying the third-layer restrictions}

Fix an entering word and condition on a realizable profile.
Given the actual first-layer words the two sides are independent.
On the low side $K=M(1-q)$ zeros of $y_0$ include $Z=2Md$ holes.
Of the $Me$ zero endpoints of mixed pairs let $X=X_0$ be the number
of holes. Let $Y$ count zero-zero pairs containing at least one hole.

Given this second-layer matching, use \eqref{eq:avoid} in the two
grandchildren. In word $00$ mark the $X$ eligible targets and
every one. In word $01$ mark the $Y$ eligible targets and the $Me$
eligible sources among the $N(q+e)$ ones. The mixed counts are
$ND_0,ND_1$ respectively. Consequently, apart from the two
factors $(K'+1)(L'+1)$ for the respective zero and one
populations $K',L'$, the joint probability of avoiding the two
events is bounded by
\[
 (1-\alpha_0)^X(1-\beta_0)^Y,\qquad
 \alpha_0=\frac{D_0}{2(1-q+e)},\qquad
 \beta_0=\frac{eD_1}{(q+e)(1-q-e)}.
\]
A coefficient with zero denominator is zero. In particular
$0\le\alpha_0,\beta_0\le1/2$.

\subsection{Paying for both kinds of holes}

Assume $0<p<1$. Write $a=1-p$, $z=d/a$, $s=Me$,
$J_0=N(1-q-e)$ and
\[
        f=Z/K=\frac{2z}{1+z},\qquad u=s/K,\qquad
        v=\frac{1-\alpha_0}{2},\qquad w=1-\beta_0 .
\]
There are $J_0$ zero-zero pairs and $2J_0+s=K$. The factor $1/2$
in $v$ is the second-layer discount of Lemma~\ref{le:path}.
We must bound the \emph{joint} moment $\E[v^X w^Y]$. The counts
$X$ and $Y$ can be strongly dependent.

For any $R_1\ge1$ put
\[
      U=1-u+uR_1,\qquad V=1-u+uvR_1,\qquad t=U/V\ge1.
\]
Then
\begin{equation}\label{eq:joint}
 \E[v^Xw^Y] \le
  (K+1)(M-K+1) R_1^{-s} U^{K-Z} V^Z
                 \bigl(1-\beta_0 f(2-f)\bigr)^{J_0}.
\end{equation}
To prove this apply Lemma~\ref{le:marks} with the holes as marked
zeros, no marked ones and $G=v^Xw^Y$. In the independent calculation
a mixed pair contributes $B'=1-f+ftv$. Put $A'=1-f+ft$.
A zero-zero pair contributes
\[
 (1-f)^2+w\bigl(2(1-f)ft+(ft)^2\bigr)
 \le (A')^2\bigl(w+(1-w)(1-f)^2\bigr),
\]
since $A'\ge1$. The remaining inequality follows from
$(1-u)A'+uR_1 B'=(1-f)U+ftV=U$. Thus
$(A')^{K-s}(R_1B')^s\le U^K$ by the arithmetic-geometric mean
inequality, and $t^{-Z}U^K=U^{K-Z}V^Z$.

The final factor in \eqref{eq:joint} is bounded by
\begin{equation}\label{eq:Y}
 (1-\beta_0 f(2-f))^{J_0}
 \le\exp\left(-M f(2-f)\frac{eD_1}{2(q+e)}\right).
\end{equation}
For the mixed pairs choose
\[
 \omega=\frac{1-z}{8},\qquad
 R_0=1+z(1+\omega),\qquad R_1=\frac{R_0}{1-z\alpha_0}.
\]
Then $1\le R_0\le2$, $R_1\ge R_0$ and $vR_1\le R_0/2$.
We have $K-Z=M(a-d)$ and $Z=2Md$.

For $d>0$, divide $\ln(U^{K-Z} V^Z)$ by $Md$.
It is at most $\omega u-(1-z)u^2/4$. Indeed the linear coefficient is
\[
        \bigl((a-d)(R_1-1)+2d(vR_1-1)\bigr)/d=\omega .
\]
Use $\ln(1+x)\le x-x^2/(2(1+x))$ for $x\ge0$ and
$\ln(1-x)\le-x-x^2/2$ for $0\le x<1$, both by integration.
Since $u\le1$, four times the magnitude of the resulting quadratic
coefficient is at least
\begin{align*}
 \frac{2(1-z)}z\frac{(R_1-1)^2}{R_1}+4(1-vR_1)^2
 &\ge\frac{1-z}z(R_0-1)^2+(2-R_0)^2\\
 &=1-z+\frac{(R_0-1-z)^2}{z}.
\end{align*}
The first inequality uses monotonicity of $(x-1)^2/x$ for $x\ge1$.
Maximizing the quadratic gives at most $(1-z)/64$. Since
$\ln R_1\ge\ln R_0+z\alpha_0$, we obtain
\begin{equation}\label{eq:X}
 R_1^{-s} U^{K-Z} V^Z\le\exp\left(
 M\left[\frac{d(1-z)}{64}-e\ln R_0-z\frac{eD_0}{2(1-q+e)}\right]\right).
\end{equation}
For $d=0$ this holds directly. With only two layers set
$D_0=D_1=0$. Then \eqref{eq:joint}--\eqref{eq:X} apply with
$\alpha_0=\beta_0=0$ and no third-layer factors.
With one layer only the first-layer weight is needed.

\subsection{One simultaneous inequality}

At a nonconstant node define
\begin{equation}\label{eq:more}
 \begin{gathered}
 z_0=d/(1-p),\qquad z_1=d/p,\qquad E_i=\frac{z_i d_i}{2(1+z_i)},\\
 Z_i=\frac{4z_i}{(1+z_i)^2},\qquad
 \lambda_i=\lgx\bigl(1+z_i(1+(1-z_i)/8)\bigr).
 \end{gathered}
\end{equation}
Use zero at constant nodes. Write $E_{ij}$ for component $j$ at
child $i$. On the low side, for instance,
$E_{00}=eD_0/(2(1-q+e))$ and $E_{01}=eD_1/(2(q+e))$, with zero for
an empty population. Set
\[
 \whB=B+\frac{d(2-z_0-z_1)}{64},\qquad
 A_\ast=\sum_{i=0,1}
       (C_i+\ell\lambda_i d_i+z_iE_{ii}+Z_iE_{i,1-i}) .
\]

\begin{lemma}\label{le:budget}
For all sufficiently large $R$ there is a choice of all permutations
such that for every internal node and every word entering that node,
\[
                            A_\ast\le\whB+2\eta ,
                 \qquad \eta=2^{-3R}.
\]
\end{lemma}

\begin{proof}
Fix a profile. For fixed wiring, if any word realizes that profile,
the total eligible weight is at least one. Indeed, choose its
distance-three image, take the representative above and use
Lemma~\ref{le:path}. For a shallower tree use just that lemma.
For the upper bound on the expected eligible weight we impose only
the necessary conditions, conditioning on the profile before testing
these conditions.

There are at most $\exp(nH(p))$ possible inputs. Use
\eqref{eq:profile}, the factor $2^{-nd}$ and
\eqref{eq:joint}--\eqref{eq:X} on each side, reflecting on the right.
In particular $f(2-f)=Z_0$ on the left. Since
$2(H(p)-C-\ell d)=B-C_0-C_1$, the probability of any realization
of the profile is at most
\[
             (r+1)^{a+11}\exp\bigl(n(\whB-A_\ast)/2\bigr),
\]
where $a=n/m$ is the number of leaves. In addition to the $a-1$
factors in \eqref{eq:profile}, Lemma~\ref{le:marks} costs at most
$(r+1)^2$ at each of the two children and four grandchildren.
For one layer only, the unused slack in $\whB$ is nonnegative.

There are at most $(r+1)^a$ choices of the entering count and the
$a-1$ split counts. For a violation the union bound is at most
$(r+1)^{2a+11}\exp(-a2^{3R})$ at that node. Its sum over fewer
than $r$ internal nodes tends to zero since $\ln(r+1)=O(R)$.
This argument starts a fresh count at each root. It does not
multiply multiplicities from overlapping subtrees.
\end{proof}

\section{A potential with history}\label{sec:potential}

Attach a state $h\in\{0,1,2,3,4\}$ to each node, initially 2.
A low exit decreases it by one and a high exit increases it by one,
clipping at the endpoints. Denote these successors by $h_0,h_1$.
The edge multipliers are $M_0=m_h$, $M_1=1/m_h$, where
\[
 m_0=\frac{4323911652122}{Q},\quad
 m_1=\frac{4360821545986}{Q},\quad
 m_2=1,\quad m_3=1/m_1,\quad m_4=1/m_0 .
\]
This state is computed in physical left-right order. On complementing
all bits and exchanging children throughout a subtree, replace $h$
by $4-h$. Each multiplier then equals its original counterpart.

Put $\alpha=3518437208883/Q$, $P(p)=(p(1-p))^\alpha$ and
$\xx(p)=-\lgx\min(p,1-p)$ at nonconstant nodes. To evaluate a
potential at a node, orient its subtree so that $p\le1/2$,
reflecting the state and all subscripts if needed. In this orientation use
\begin{equation}\label{eq:W}
 W_h=P(p)\min_{b,g,k}\left\{ U_{hbgk}(\xx(p))+
      \frac{bC+g\ell d+k_0E_0+k_1E_1}{H(p)}\right\}.
\end{equation}
At $p=1/2$ take the smaller value over the two orientations. At
$p=0,1$ put $W_h=0$. When no orientation is specified the subscript
refers to the physical state at the node.

The grids for $b,g$ have 40 and 12 nonnegative entries respectively,
including zero. The component price $k=(k_0,k_1)$ runs through
$(v,4v),(4v,v)$ for four nonnegative $v$ including zero, hence
seven distinct pairs. The functions $U$ are positive linear
interpolants on 240 knots from 1 to 64, constant thereafter.
The data and their layout are given in Appendix~\ref{sec:interval}.
The zero prices and the positive minimum entry imply, uniformly,
\begin{equation}\label{eq:sandwich}
       c_1\min(p,1-p)\le W_h\le c_2 P(p)
\end{equation}
for some $c_1,c_2>0$, since $0<\alpha<1$.

\newpage
\begin{lemma}[Numerical inequality]\label{le:num}
In the parent's orientation take $0<p\le1/2$ and $0\le d\le p$.
For nonconstant children put
\[
 w_i=\frac{P(p_i)}{2P(p)},\qquad
 F_i=\frac{H(p_i)}{2w_i H(p)},\qquad a=\frac{\ell d}{H(p)}.
\]
Constant children contribute zero. For every $h,b,k$ there are a number
$0\le u\le9$ and convex combinations of child price entries whose
means, expressed in the parent's orientation, satisfy
\begin{equation}\label{eq:prices}
\begin{aligned}
 \bar b_i&\le(F_i/M_i)(\rho b+u),\\
 \bar g_i&\le(F_i/M_i)
       \left(u\lambda_i+\frac{\rho k_i z_i}{(1+z_i)\ell}\right),\\
 \bar k_{ii}&\le(F_i/M_i)u z_i,\qquad
 \bar k_{i,1-i}\le(F_i/M_i)u Z_i
\end{aligned}
\end{equation}
and, with the same combinations of table values,
\begin{equation}\label{eq:values}
 \sum_i M_i w_i\bar U_i+\frac{u\whB}{2H(p)}
 \le \rho\left(\min_g\{U_{hbgk}(\xx(p))+ga\}+
                              b\frac{I}{H(p)}\right).
\end{equation}
For a reflected child use state $4-h_i$ and exchange its two
component prices. At $\xx(p)\ge65$ we also allow $u=0$ and only
the first inequality in \eqref{eq:prices}, provided the left side
of \eqref{eq:values} is increased by
\begin{equation}\label{eq:fee}
     \sum_i M_i w_i\,\frac{p_i}{H(p_i)}
              \left(\ell\bar g_i+\frac{\bar k_{i0}+\bar k_{i1}}2\right).
\end{equation}
\end{lemma}

The interval proof in Appendix~\ref{sec:interval} covers all real
$p,d$ in the stated domain. The price of each child resource has
been divided by the corresponding multiplier. This allows a history
to change the cost of the two exits without changing the resource
inequality of Lemma~\ref{le:budget}.

\begin{lemma}\label{le:contract}
For the fixed tree from Lemma~\ref{le:budget}, every internal node
and every entering word satisfy
\[
              \tfrac12\sum_i M_i W_{h_i}(\text{child }i)
                 \le \rho W_h+O(\eta^\alpha) .
\]
\end{lemma}

\begin{proof}
Assume the parent nonconstant. Use its minimizing orientation
and the combinations in Lemma~\ref{le:num} as upper bounds on the
child minima. Since $M_i w_i F_i/M_i=H(p_i)/(2H(p))$,
\eqref{eq:prices} gives
\begin{align*}
 \frac{\sum_i M_i W_{h_i}}{2P(p)}
 &\le \sum_i M_iw_i\bar U_i+
      \frac{\rho}{H(p)}\left(b(C-I)+\sum_i k_i E_i\right)
                  +\frac{uA_\ast}{2H(p)} .
\end{align*}
For example the term with $k_i$ is precisely
$\rho k_i z_i d_i/(2(1+z_i)H(p))$. Apply Lemma~\ref{le:budget},
then \eqref{eq:values}, and minimize over $b,k$. In the optional
case \eqref{eq:fee} pays the child terms with $g,k$ since
$d_i\le p_i$ and $E_{ij}\le d_{ij}/4\le p_i/2$. The corresponding
parent terms are nonnegative. The calculation is invariant under
reflection of the parent.

For $p\ge\eta$ in the chosen orientation the additive loss is at
most $9P(p)\eta/H(p)=O(\eta^\alpha)$ using $H(p)\ge p\ell$.
For $p<\eta$ both $p_i\le2\eta$ and \eqref{eq:sandwich} suffices,
since the multipliers are bounded. Constant parents give zero.
\end{proof}

\section{Cutting the tree at unequal depths}\label{sec:stop}

\begin{proof}[Proof of Proposition~\ref{pr:comp}]
At a node let $L$ be the product of the edge factors $M_i/\rho$
on its path from the root. The root has $L=1$. Stop at the first
node with
\[
                      L\ge B_R=2^{R+\lceil\sqrt R\rceil+1} .
\]
All factors exceed one and $(m_0/\rho)^{32}>4$ by integer
multiplication. Hence for large $R$ every path stops by depth $D$.
The overshoot factor is at most $1/(m_0\rho)$. Remove all comparisons
at and below each stopped node. The cut depends only on the path in the tree,
as in Figure~\ref{fig:cut}. No density, split count, charge or input
value participates in deciding where to stop.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,x=1.04cm,y=.66cm,
  live/.style={circle,fill,inner sep=1.55pt},
  stop/.style={rectangle,draw,fill=white,inner sep=2.3pt}]
 \draw[semithick] (0,0)--(-2,-1)--(-3,-2)--(-3.5,-3)
    (-3,-2)--(-2.5,-3) (-2,-1)--(-1,-2)
    (0,0)--(2,-1)--(3,-2)--(3.5,-3)
    (3,-2)--(2.5,-3) (2,-1)--(1,-2);
 \draw[densely dashed,black!50] (-1,-2)--(-1.5,-3)
    (-1,-2)--(-.5,-3) (1,-2)--(.5,-3) (1,-2)--(1.5,-3);
 \foreach \x/\y in {0/0,-2/-1,2/-1,-3/-2,3/-2}
      \node[live] at (\x,\y) {};
 \foreach \x/\y in {-1/-2,1/-2,-3.5/-3,-2.5/-3,2.5/-3,3.5/-3}
      \node[stop] at (\x,\y) {};
 \node[anchor=east] at (-.9,-.25) {low};
 \node[anchor=west] at (.9,-.25) {high};
 \node[anchor=west] at (4,0) {$r$};
 \node[anchor=west] at (4,-1) {$r/2$};
 \node[anchor=west] at (4,-2) {$r/4$};
 \node[anchor=west] at (4,-3) {$r/8$};
\end{tikzpicture}
\caption{An example with the smaller threshold $\rho^{-2}$.
At depth two the outer nodes have $L=m_1/\rho^2$ and the inner
ones $L=1/(m_1\rho^2)$. The outer paths stop one step later since
$m_0m_1>\rho$. Squares bypass the dashed comparisons. The labels
on the right give the width of a node.}\label{fig:cut}
\end{figure}

Choose a fair random path for analysis, freezing it at its stopping
time $T$. At each active step the two increments of $\ln L$ have
mean $-\ln\rho$ since $M_0M_1=1$. Activity is known before the
next coin. With zero increments after stopping, summing the
conditional expectations over the fixed horizon $D$ gives
\[
       (-\ln\rho)\E T=\E\ln L_T=\ln B_R+O(1).
\]
A particular active node at depth $j$ has width $r2^{-j}$ and
costs exactly $r2^{-j}/2$ gates. The path visits it with probability
$2^{-j}$. Thus the cost divided by $r$ equals
$\E T/2=R\ell/(-2\ln\rho)+O(\sqrt R)$.

Now fix any input. Define all potentials using the complete tree,
including its discarded subtrees. Words entering stopped nodes
are identical in the complete and cut circuits. This point permits
Lemma~\ref{le:contract} even at the last active step.
The conditional mean of the next $LW$ is at most the current
value plus $O(L\eta^\alpha)$ before stopping. Since $L<B_R$
then and the initial potential is bounded, summation gives
\[
 \E[L_T W_T]\le O(1)+O(DB_R\eta^\alpha),\qquad
 \E W_T\le O(B_R^{-1})+O(D\eta^\alpha).
\]
By \eqref{eq:sandwich} and $3\alpha>1$ the expected minority
fraction at stopping is at most $2^{-R}$ for sufficiently large $R$.
This is the total minority count divided by $r$. Round every stopped
word to its majority. The centers constant on each stopped block
form one family common to all inputs, of log size at most
$2^D\ell\le r2^{-R}$. This proves the cover, and the strict choice
$k>\kk$ absorbs the $O(\sqrt R)$ in the gate count.
\end{proof}

\section{Wiring and error}\label{sec:wiring}

We turn to Proposition~\ref{pr:transfer}. Hereafter dyadic means a power
of two with nonnegative integer exponent. For a binary word $x$ with $z$ zeros
write $s_z=0^z1^{n-z}$. Let $P_i$ count ones in the first $i$ positions
and $Z_i$ zeros in the remaining positions. Use the error
\[
                 e(x)=P_z=Z_z=\max_{0\le i\le n}\min(P_i,Z_i).
\]
Indeed $Z_i-P_i=z-i$ and the counts move in opposite directions.
Deleting positions cannot increase the maximum, since every cut
in the shortened word comes from a cut in the original.

For two words of equal length let $\Delta(x,y)$ be the larger of
the counts of disagreements in each direction. This is a metric
by the two directed triangle inequalities. The counts at a cut
change by at most $\Delta$, so $|e(x)-e(y)|\le\Delta(x,y)$.
In particular $e(x)=\Delta(x,s_z)$ and the distance to any sorted
word bounds the error. A common circuit of comparators and
permutations is monotone and preserves weight. Applying it to
$x\land y$ shows that the number of common ones cannot decrease.
Hence neither directed count increases. Projection to a subset
of positions is also nonexpanding. Covers in Hamming distance
are valid for $\Delta$. Product covers on disjoint sets add log
sizes and at most add radii.

\head{Removing permutations.}
Call a gate increasing if it places the smaller value at the
smaller physical index. For a fixed circuit $f$ with arbitrary
wiring, carry physical labels along the wires, starting in input
order. At each comparison of two labels put an increasing gate
between them, assigning the lower label to the minimum port
and the higher label to the maximum port. Permutations just
transport the labels. This gives $f=\pi\circ g$ with $g$ an
increasing network of the same size and $\pi$ a fixed permutation.
Since $g(s_z)=s_z$,
\begin{equation}\label{eq:relabel}
 e(g(x))=\Delta(f(x),f(s_z))\le e(f(x))+e(f(s_z)).
\end{equation}
For an exact sorter $\pi$ fixes every $s_z$, hence is the identity.
Increasing gates never increase the one count of any prefix or
the zero count of any suffix.

\head{Removing padding.}
Pad on the right with sentinels higher than both bits. Projection
of sentinels to ones preserves the initial error and commutes with
each comparison. Trace their paths using the higher output against
a real key and fixed labels to resolve ties. These paths are
independent of the real inputs. Splice through the real paths at
the omitted gates and delete the sentinel outputs in their resulting
positions. Error cannot increase under this deletion. The result may
have fixed permutations, which can be removed at the end of the
whole exact construction. If the padded circuit is increasing, high
padding stays on the right and deletion preserves the increasing
property.

\head{A deviation estimate.}
Reveal random choices successively. Suppose the conditional
expectation of $Y$ after choice $j$, with the past fixed, ranges
over an interval of length at most $c_j$. For $a>0$,
\begin{equation}\label{eq:dev}
       \Pr(Y-\E Y\ge a)\le\exp(-2a^2/\textstyle\sum_j c_j^2),
\end{equation}
and likewise in the other direction. If the denominator is zero
there is no deviation. Indeed the change of conditional expectation
has conditional mean zero. Its conditional log moment generating
function at $t$ has second derivative equal to the variance under
exponential reweighting, at most $c_j^2/4$ by measuring squared
distance from the interval midpoint. Integration twice gives the
bound $t^2c_j^2/8$. Iterate the conditional estimates and apply
Markov's inequality with $t=4a/\sum c_j^2$. For a random permutation
we can couple completions after different next choices by a single
transposition.

\section{Sweeps, reserves and windows}\label{sec:sweep}

\begin{lemma}[Two blocks]\label{le:half}
On two blocks of dyadic size $M$ there is an increasing network
of at most $400M$ gates halving the number of ones on the left
whenever at most $M/5$ ones are present in all.
\end{lemma}

\begin{proof}
Induct on $M$, with $M=1,2$ immediate. First compare each left
wire with 128 uniformly random right wires, independently with
replacement. A surviving left one forces all its neighbors to be
final right ones, since these gates move ones only to the right.
Counting subsets on both sides, the probability that some set of
more than $M/64$ left wires has all its neighbors in a set of size
at most $M/5$ is at most $4^M(1/5)^{128M/64}<1$. Fix wiring that
therefore leaves $x\le M/64$ left ones.

Within the left block compare every wire in the first three quarters
to 16 independent uniform wires in the last quarter. Some choice
leaves at most $x/4$ ones in those first quarters simultaneously
for all eligible words. Indeed $j>x/4$ survivors would have all
neighbors among at most $3j$ wires in the last quarter. For
$1\le j\le M/64$ and $v=j/M$ this has probability at most
\[
 \binom Mj\binom{M/4}{3j}(12v)^{16j}
       \le\left[\frac3v\left(\frac1{4v}\right)^3(12v)^{16}\right]^j
       <4^{-j}.
\]
Use $\binom ab\le(3a/b)^b$ by the degree-$b$ term of
$(1+b/a)^a\le\exp(b)$, and evaluate the increasing bracket at $1/64$.
Sum over $j$.

In the right block compare each wire of its first quarter to 128
uniform wires in the rest. A choice leaves at most $M/64$ ones
in this quarter by $2^M(4/15)^{128M/64}<1$. The last left quarter
and first right quarter together now have at most $M/32\le(M/4)/5$
ones. Apply induction twice to these quarters. If $j\le x/4$
were left in the first three quarters, the left block ends with
at most $j+(x-j)/4\le x/2$ ones. The cost divided by $M$ is at most
$128+12+32+2(400/4)<400$.
\end{proof}

\head{Two sweeps.}
On a row of such blocks visit adjacent pairs from left to right.
At each pair apply a perfect increasing matching across the pair,
then Lemma~\ref{le:half} $s$ times. Suppose the first $i+1$ blocks
initially contain at most $E\le M/5$ ones. During the first $i$
visits the joint count is at most $E$. At each visit the matching
leaves at most the number of ones of the fresh right block on the
left. These right blocks are distinct and each left block is
finished after its visit. Thus at most $2^{-s}E$ ones remain in
the first $i$ blocks. Reflect order and complement bits for a
return sweep, giving the corresponding suffix bound on zeros.
Each sweep preserves the other's bound. The cost per wire is at
most $2(1+400s)$.

\subsection{Gathering a small population}

Consider a reduction by $b$ bits from allowance $E$ to $F=2^{-b}E$.
Use dyadic integers $E,F,J$ with $J\ge\max(32,b)$. Put
\begin{equation}\label{eq:blocks}
 g=J^2,\qquad W=J^4E,\qquad V=W/J,\qquad A=J^5,\qquad
 u=\lceil\lgx(b+10)\rceil.
\end{equation}
Thus $JW=AE$. We use only sufficiently large $b$ so that
$2u/g\le1/(2J)$. Each block of $W$ wires starts fully active.
For $u$ rounds randomly partition the active wires in each block
into groups of size $g$, absorbing any remainder into the last group.
Use fresh independent permutations of the active positions.
In each group extract a maximum by a tournament and then a minimum
of the remaining wires. Freeze both ports for the subsequent rounds.
The greatest and smallest indices in the group serve as these ports
using increasing gates. The operation costs less than two gates per
active wire per round. At most $2uW/g\le V/2$ wires in a block
are frozen in all.

\begin{lemma}\label{le:gather}
Fix any collection of whole blocks and any entering word with at
most $4E$ ones in them. Except with probability $u2^{-F/128}$ or
less, at most $F/128$ ones in those blocks remain active. The same
bound holds for zeros.
\end{lemma}

\begin{proof}
Put $a_i=\max(F/128,4E\,2^{1-2^i})$. Then $a_0=4E$,
$a_u=F/128$ and $a_i^2\le8Ea_{i+1}$. If $k\le a_i$ active ones
enter a round, there can remain no more than the number of those
ones hitting a group already hit by a previous one. Expose the
marked slots without replacement within their respective blocks.
At each reveal the conditional repeat probability is at most
$8gk/W$, since a group has fewer than $2g$ slots and at least
$W/2-4E\ge W/4$ slots are available. For $j=\lceil a_{i+1}\rceil$,
choose the repeat times and condition successively. The probability
of exceeding $a_{i+1}$ is at most
\[
 \binom kj(8gk/W)^j\le(24gk^2/(Wj))^j
              \le(192/J^2)^j\le2^{-j},
\]
with probability zero if $j>k$. Sum over the first failing round.
Each group containing a zero also freezes at least one zero,
which gives the other assertion.
\end{proof}

\head{Windows.}
Pad high to a multiple of $JW$. Process the consecutive windows of
$J$ blocks and next the disjoint windows of eight blocks centered
at their internal junctions. The true cut after $z$ positions is
inside a window with margin at least $W$ at each end internal
to the array. If the cut is within $W$ of a junction, use its
centered window. The proof singles out this window while the
network processes all of them.

If, as the chosen window starts, there are $x$ ones before it and
$y$ zeros after it, and the cut is $q$ positions inside, the window
has $q+x-y$ zeros. Sorting it exactly would give global error
$x+(y-x)_+=\max(x,y)$. By the metric bound, local error at most
$L$ therefore gives
\begin{equation}\label{eq:window}
                         e_{\rm out}\le\max(x,y)+L .
\end{equation}
Before the chosen window increasing gates preserve bounds on both
exterior loads. After it they preserve the error guarantee.

\section{A tree for a prescribed family}\label{sec:bins}

This second tree has a different purpose. We need an increasing
network that orders every word of a given finite family up to
small error. First construct a distribution of networks with a
failure bound for each individual word.

For a large integer $h$ put $K=2^h$ and divide $[0,1]$ into $K$
equal bins. Start with the uniform continuous distribution. At each
node compare two independent copies of a variable with the current
distribution function $F$. The two port distributions have functions
$F^2$ and $2F-F^2$. Follow a fair random port. Stop as soon as one
bin has mass at most $1/K$ on each side of it, meaning that each
of the two entire tails has that bound. Also truncate at depth
$d=8h(h+1)$. The circuit designer computes the distributions from
the history, so the stopping decisions are fixed before execution.

\begin{lemma}\label{le:time}
Without truncation the expected stopping time from any distribution
of bin masses is at most $h/\gamma+O(\log h)$. The probability of
not having stopped by depth $d$ is at most $2^{-h-1}$ for large $h$.
\end{lemma}

\begin{proof}
First continue the process after stopping. Let a bin of current mass
$u$ occupy the interval of length $u$ centered at $c$ on the
cumulative probability axis and put $\delta=2c-1$. By transforming
the two endpoints, its two next masses are $u(1\pm\delta)$, with
next midpoint parameters $\delta\mp(1-\delta^2-u^2)/2$.
Thus each mass is a martingale.

For $u\le31/32$ the expected increase of its square over two steps
is at least $2^{-16}u^2$. At $|\delta|\ge1/256$ the one-step
variance $u^2\delta^2$ suffices. Otherwise the two new masses are
at least $u/2$ and both new parameters have magnitude at least
$1/64$. Use the second-step variance. Other bins have nonnegative
expected increase. Sum over bins and telescope on the two time
parities using $\sum u^2\le1$. This gives
\begin{equation}\label{eq:visits}
 \sum_{j\ge0}\E\left[\ind_{\{\max u\le31/32\}}\sum u^2\right]\le2^{17},
\end{equation}
where the masses in the summand are those at step $j$. Terms
after stopping may be dropped. In particular at most $2^{19}$
visits with $1/2<\max u\le31/32$ are expected before stopping.

For $\varphi(v)=v\lgx v$ with $\varphi(0)=0$, the expected decrease
of entropy in bits in one step is nonnegative by concavity and equals
\[
            \sum_{\rm bins} u\,
            \frac{\varphi(2c)+\varphi(2-2c)}2 .
\]
Replacing midpoint values by averages on their intervals gives
$\int_0^1\varphi(2s)\,\dd s=\gamma$. For either affine argument
$V$ at a uniform point in an interval of length $u>0$,
\[
 \E\varphi(V)-\varphi(\E V)
 \le\frac{\Var(V)}{\ell\,\E V}\le3u .
\]
Indeed use $\ln x\le x-1$, $\Var(V)=u^2/3$ and $\E V\ge u$.
Hence the expected decrease is at least $\gamma-3\sum u^2$.
Initial entropy is at most $h$. Telescoping up to stopping and using
\eqref{eq:visits} bounds the expected number of active visits with
$\max u\le31/32$ by $(h+3\cdot2^{17})/\gamma$.

For visits with a larger bin use a separate score. If a bin has
mass above $1/2$ give each of its two tails of mass $a$ the score
\[
       L(a)=\lgx\min\{h,\max(1,\tfrac12\lgx(1/a))\},
                     \qquad L(0)=\lgx h .
\]
Use the sum of the two scores, zero if no such bin exists, and
freeze at stopping. A bin of mass above $31/32$ stays above $1/2$
on the next step. Each nonzero tail squares with probability
$1/2$ and otherwise grows by at most a factor of two. Growth loses
at most $\lgx(5/4)<1/3$ since $\lgx(1/a)\ge5$. While active at
least one tail exceeds $1/K$, gaining a full unit on squaring.
The expected increase in the sum is at least $1/2-1/3=1/6$.
At other steps a loss can occur only on the intermediate visits
bounded above and costs at most $2\lgx h$ each. The score is
between zero and $2\lgx h$, so there are $O(\log h)$ expected
active visits with $\max u>31/32$. All telescoping estimates hold
first up to any finite time and then in the limit.

The resulting mean bound is at most $4h$ for large $h$, conditionally
also from every unfinished history. Apply Markov's inequality in
$h+1$ successive periods of $8h$ steps.
\end{proof}

\begin{lemma}\label{le:fixed}
On a multiple $m$ of $2^d$ wires there is a distribution of increasing
networks, each of cost per wire at most
$\tau_h=h/(2\gamma)+O(\log h)$, such that for every fixed binary
word and $s>0$,
\begin{equation}\label{eq:fixed}
        \Pr\{e_{\rm out}>2(4m/K+\sqrt m+s)\}
                                  \le2\exp(-2s^2/m).
\end{equation}
\end{lemma}

\begin{proof}
On $2^d$ wires each active history at depth $j$ has one representative
from each consecutive group of $2^j$ inputs. Pair representatives
of successive disjoint groups at this history. This constructs
the two successor histories with independent inputs to each
comparison on independent uniform real data. A stopped history
bypasses later levels, without affecting representatives for the
other histories. Its wire fraction is its fair path probability.
The cost per wire is half the truncated mean time by the same
count as in Section~\ref{sec:stop}.

Use disjoint copies and precede them by one uniform permutation
of the $m$ inputs. Order output positions by the predicted bins
of their histories, assigning any bin to unfinished ones.
On independent uniform real inputs take a threshold at $z/m$,
calling smaller values zeros. Predict zero for bins strictly
before the threshold bin and one otherwise, using an adjacent
bin at an endpoint. This is a sorted template. A disagreement
requires an unfinished history, a value outside its predicted
bin, or a value in the threshold bin. These contribute at most
$m/(2K)$, $2m/K$ and $m/K$ in expectation. The last assertion
uses conservation of the multiset of values. Thus the expected
error is at most $4m/K$.

Correct the entering bits to exactly $z$ zeros by uniformly flipping
the surplus of one sign. The expected number flipped is at most
$\sqrt m$ by binomial variance. Exchangeability gives the uniform
word of this weight, as obtained by permuting any one fixed input.
Nonexpansion gives an expected error bound $4m/K+\sqrt m$.
Exposing the permutation, a transposition changes the entering
word by at most one in $\Delta$. Apply \eqref{eq:dev} with $c_j=1$
and also test the sorted input of the same weight under the same
permutation. A union bound and \eqref{eq:relabel} prove the lemma.
\end{proof}

\section{Ordering a small family}\label{sec:family}

\begin{lemma}\label{le:family}
For every $\delta>0$ and all sufficiently large integers $R$, let $T$
be dyadic, $n\le2^R T$ and $\mathcal A\subseteq\bits^n$ have size
at most $\exp(8T)$. One increasing network gives error at most
$T$ for every member of $\mathcal A$ at cost per wire at most
$(1/(2\gamma)+\delta)R$.
\end{lemma}

\begin{proof}
Choose a large fixed $b$, take $J$ to be the least dyadic integer
at least $b$ and use \eqref{eq:blocks}. In the preceding section take
\[
                  h=b+5\lgx J+12,\qquad d=8h(h+1).
\]
Start at allowance $2^R T$. Halve for free until the smallest
allowance still at least $n$, stopping at $T$ if it suffices.
The first paid allowance is at most $2n$. At each stage the family
is the image of the original one under the choices already fixed.

\head{Large reductions.}
While $E\ge2^d T$, reduce it to $F=2^{-b}E$. Pad to a multiple of
$JW=AE$. For a fixed word the whole blocks before its true cut
contain at most $E$ ones in all. Whole blocks after it contain
at most $E$ zeros. Apply Lemma~\ref{le:gather} and enlarge the
frozen set to $V$ positions per block, called the reserve. Except
with probability at most $2u2^{-F/128}$, the two exterior populations
off the reserves are each at most $F/128$. Sweep the reserves in
both directions with $s=b+7$. The reserve prefix at any block boundary
at least $W$ before the cut now has at most $F/128$ ones. Indeed
the prefix including one further block had at most $E\le V/5$ ones.
The analogous suffix bound holds for zeros. Thus both exterior
loads at the chosen window are at most $F/64$.

Use independent circuits from Lemma~\ref{le:fixed} for the two
window passes. The chosen window has length $m$ divisible by
$2^d$ and at most $AE$. We have $4m/K\le F/64$ since
$K=2^{b+12}A$. Also $\sqrt m\le F/64$ for large $b$, since
$E\ge2^d T$. Take $s=F/64$ in \eqref{eq:fixed}, conditionally on
the entering word of the chosen window. Failure of the local error
bound $F/8$ has probability at most $2\exp(-F^2/(2048AE))$.
Use \eqref{eq:window} for global error below $F$. For large $b$,
\[
     \exp(8T)\bigl(2u2^{-F/128}+2\exp(-F^2/(2048AE))\bigr)<1
\]
uniformly for $T\ge1$, because $F\ge2^{d-b}T$ and
$F^2/(AE)\ge 2^{d-2b}T/A$. Thus one choice works for the whole
family. Remove padding. The cost per padded wire is at most
\[
          P_b=2u+\frac{2(1+400(b+7))}{J}+(1+8/J)\tau_h,
                 \qquad \limsup_{b\to\infty}P_b/b\le1/(2\gamma).
\]

\head{Remaining halvings.}
For a step from $2w$ to $w\ge T$, use $2^{14}$ independent rounds.
In each round assign every position independently to one of $w$
uniform lanes. Sweep consecutive positions of each lane in physical
order with increasing gates, first forwards then backwards.
A lane containing both a prefix one and a suffix zero across the
true cut corrects at least one error. The forward sweep brings a one
to the boundary. If it does not cross there, it stays on the prefix
side of that boundary and a zero reaches it on the return sweep.

While error exceeds $w$, mark $w$ errors of each sign. The mean
number of lanes hit by both sets is
$w(1-(1-1/w)^w)^2\ge w/4$. Changing one of the $2w$ choices changes
the count by at most one. By \eqref{eq:dev} fewer than $w/8$
such lanes occur with probability at most $\exp(-w/64)$.
Eight successful rounds suffice. A failing trajectory has at most
seven successes. Allowing seven arbitrary exceptions and conditioning
on previous rounds, the probability of any failure in the family
is at most
\[
       \exp(8T)(2^{14})^7\exp(-(2^{14}-7)w/64)<1,
\]
even for $w=T=1$. Each round costs at most $2n$ gates.

There are at most $R/b$ large reductions and fewer than $d$ remaining
halvings. The large allowances sum to at most $4n$, so padding adds
at most $4An$ wires over these reductions. The total cost per wire
is at most $(P_b/b)R+4AP_b+2^{15}d$. Choose $b$ first, then $R$
sufficiently large. This proves the assertion.
\end{proof}

\section{The reduction for all inputs and all widths}\label{sec:all}

Fix $k>\kk$ and $\delta>0$. Choose a large integer $R$ for
Proposition~\ref{pr:comp} and Lemma~\ref{le:family}. Let $J$ be
the least dyadic integer at least $R$, and in \eqref{eq:blocks} use
\begin{equation}\label{eq:outer}
              b=R-5\lgx J-24,\quad F=2^{-b}E,\quad T=F/64 .
\end{equation}
We carry out the reduction for dyadic $E\ge r$ and $F\ge 2^R$.
In particular $T$ is dyadic, $V,W,JW$ are multiples of $r$ and
$JW=AE=2^{R-24}F$. Any tiling by copies of the compressor on at
most $JW$ positions has a cover with radius and log size each at most
$2^{-24}F$. This follows by taking product covers.

\subsection{Controlling the sum over many blocks}

Pad on the right to a multiple of $JW$. First compress each
$W$-block by such a tiling. For the gathering operation test in
one block all cover centers of weight at most $2E+2^{-24}F$ and
also those with at most that many zeros. Their tested population
has size at most $4E$ in each case. By Lemma~\ref{le:gather}
the probability of any failure is at most
\[
                        2u\exp(2^{-24}F)\,2^{-F/128}<1
\]
for large $R$, uniformly since $F\ge2^R$ and $u=O(\log R)$.
Fix this block operation once and copy it. For any original block
of weight at most $2E$ a covering center was tested. Nonexpansion
therefore bounds the number of ones outside the frozen set after
gathering by $F/128+2^{-24}F\le F/64$. There is the same assertion
for zeros.

An absolute allowance per block could accumulate over many blocks.
We use the following monotonicity argument of \cite{Image}.

\begin{lemma}\label{le:leak}
Suppose a monotone Boolean map puts at most $t$ ones on positions
$A'$ for every input of weight at most $2E$. One can remove at most
$t$ fixed positions from $A'$ so that every input of weight $q\le E$
puts at most $tq/E$ ones on the remaining positions.
\end{lemma}

\begin{proof}
Start with no removals. For each violation record a witnessing
input and remove all its one positions still in $A'$. If the sum of
the recorded weights first exceeds $E$, it is at most $2E$. The
coordinatewise union of the inputs forces more than $t$ ones on
the original positions by monotonicity, a contradiction. Before
that point the same union bounds the total number removed by $t$.
Each violation strictly enlarges the removed set, so the process
terminates.
\end{proof}

Apply the lemma to the full block map with $t=F/64$ on the unfrozen
positions. Repeat with both inputs and outputs complemented for
zeros. The frozen set and both removed sets fit in $V$ positions
since $V/2+2F/64\le V$. Enlarge to this size and call these
positions the reserve. The choice is independent of the input.

\subsection{One reduction}

Suppose initially the word had error at most $E$. At a block
boundary at least $W$ before the true cut, the original prefix
including one further block contained at most $E$ ones. So far all
operations preserve whole-block counts. Off the reserves the ones
in the prefix total at most $F/64$ by Lemma~\ref{le:leak}, summing
the proportional bounds. Sweep the reserves with $s=b+6$ as in
Section~\ref{sec:sweep}, using $E\le V/5$. Their prefix then has
at most $F/64$ ones too. The total exterior load is at most $F/32$.
The corresponding suffix estimate holds for zeros.

Recompress each reserve with a fresh tiling. This preserves whole-block
counts. In a first-pass window of $J$ blocks, the off-reserve
positions retain the cover obtained by applying the gathering
maps to the original cover centers and projecting. The sweeps did
not touch these positions. Combine with the fresh reserve cover,
allowing all combinations. The radius and log size are both at most
$2^{-23}F$. In particular the log size is at most $8T$, and
$JW\le2^R T$. Apply Lemma~\ref{le:family} to the centers with
allowance $T$. The operation is increasing and gives every actual
window input local error at most $T+2^{-23}F<F/32$.

At the eight-block junctions the earlier covers may have been
destroyed. Compress each entire junction window anew and use
Lemma~\ref{le:family} on its centers. This gives local error below
$F/32$ for every word of this window. Convert the combined local
operation to an increasing network by \eqref{eq:relabel}, for local
error at most $F/16$. Both passes after reserve recompression
therefore use increasing gates. The window selected in
Section~\ref{sec:sweep} starts with both exterior loads at most
$F/32$, even if it is in the second pass. Equation~\eqref{eq:window}
gives global error below $F$, which survives the remaining windows
and the removal of padding.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Operation & Cost per padded wire, at most\\
\midrule
Block compression & $\lceil kR\rceil/2$\\
Gathering & $2u$\\
Two reserve sweeps & $2(1+400(b+6))/J$\\
Reserve recompression & $\lceil kR\rceil/(2J)$\\
First window pass & $(1/(2\gamma)+\delta)R$\\
Junctions, including compression &
 $(8/J)(\lceil kR\rceil/2+(1/(2\gamma)+\delta)R)$\\
\bottomrule
\end{tabular}
\end{center}
Let $Q_R$ be the sum of this column. The reserve fraction is $1/J$
and the junction fraction at most $8/J$. Since $b/R\to1$ and
$R\le J<2R$,
\begin{equation}\label{eq:limit}
                   Q_R/b\longrightarrow k/2+1/(2\gamma)+\delta .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{pr:transfer}]
First choose $k>\kk$ and $\delta>0$ so that the limit in
\eqref{eq:limit} is strictly below $\kk/2+1/(2\gamma)+\eps$.
Then fix $R$ so large that $Q_R/b$ retains this inequality and
all the preceding large-parameter conditions hold. This also
fixes $r$ and the exit threshold independently of $n$.

Starting from $E=2^{\lceil\lgx n\rceil}$, apply the reduction while
$E\ge r$ and $E/2^b\ge2^R$, replacing $E$ by $E/2^b$ each time.
There are at most $\lceil\lgx n\rceil/b$ reductions. Their starting
allowances sum to at most $4n$, so padding costs at most $4AQ_R n$
gates in all. At exit the error is at most the constant
$\max(r,2^{R+b})$. Use that many forward and backward sweeps on
a single lane. Each round with positive error corrects at least one
error, as in Lemma~\ref{le:family}. This costs only $O_\eps(n)$ gates.

The resulting binary sorter can be made increasing with no additional
gates by Section~\ref{sec:wiring}. An inversion on any totally ordered
input would survive thresholding between its two values, whereas
thresholding commutes with each comparator. Thus the same list
sorts every input, as required.
\end{proof}

\subsection{Uniformity and limitations}

All probabilistic choices fix wiring before any input arrives.
The bin distributions used in deciding where to stop can be computed
exactly on the bin boundaries by rational operations. Successful
choices for finite block and family statements may be found by
enumeration of finite wirings and binary tests. For a uniform
generator requiring no threshold from the proof, enumerate increasing
comparator lists by length and then lexicographically, testing all
$2^n$ words. Return the first successful list, or the empty list at
$n=1$. This is an existence-based algorithm with a very large running
time. For $n\ge2$ it tests at most
$\sum_{j=0}^{S(n)}\binom n2^j$ lists and uses
$O((n+S(n))2^n)$ elementary comparisons and wire updates per list.
Theorem~\ref{th:main} bounds this by $2^{O(n\log^2 n)}$ total time,
also allowing polynomial overheads for indexing. This running time
is distinct from the comparator count of the output network.

\appendix
\section{Certificate for the weighted inequality}\label{sec:interval}

Here we prove Lemma~\ref{le:num} by finite interval arithmetic.
The positive table is the witness. No assumption on its shape as
a function of the prices is used. Numerical optimization that led
to the entries plays no part in their verification.

\subsection{Data and domain}

The input of \file{verify/walk.cpp} is the decompressed text of
\file{data/walk.txt.xz}. The first eight integers give the numbers
of $\xx,b,g$ knots, the numerators for $\alpha,\rho$, the number of
$v$ knots and the numerators for $m_0,m_1$. They are
\[
 240,\quad40,\quad12,\quad3518437208883,\quad4096270151698,\quad
 4,\quad4323911652122,\quad4360821545986 .
\]
The grids in order $\xx,b,g,v$ follow. All real data are integers
in units of $1/Q$. The verifier checks that the grids are strictly
increasing, that the first one starts at 1 and ends at 64, and that
the other three start at zero and end at values at most $32,2,2$,
respectively. There are $5\cdot240\cdot7\cdot40\cdot12$ entries
of $U$, in this order of indices, $g$ varying fastest. The seven
component prices are first $(v,4v)$ in increasing $v$, then
$(4v,v)$ in increasing positive $v$. All entries lie strictly
between 0 and 8.

Write $x=-\lgx p$, $t=d/p$, $y=1/x$. Initially take $0\le t\le1$.
Use the 239 adjacent knot intervals of $x$, then $[64,65]$, then the
tail $0\le y\le1/65$ rounded outwards. In the tail use
$0\le p\le1/Q$. When $x\ge65$, every nonconstant child has
$\xx(p_i)\ge64$, so $x=65$ suffices as a placeholder for table
lookups there. Other calculations use $y,p$. Each initial interval
and each parent history are checked with both possible orientations
of the right child. Skip a rectangle in a reflected test only if
the upper bound for $p(1+t)$ is strictly below $1/2$, or in an
unreflected test if its lower bound is strictly above $1/2$.
Either evaluation bounds the minimum at a fold. The left child
has density at most $1/2$.

\subsection{Bounds for the parent}

Use subscripts $-,+$ for interval endpoints. Put
\[
 A(p)=-\frac{(1-p)\ln(1-p)}p,\qquad
 Z=\ell+yA(p),\qquad \xi=\frac p{H(p)}=\frac yZ .
\]
The function $A$ decreases from 1 to 0 by the series
$A(p)=1-\sum_{j\ge1}p^j/(j(j+1))$. The last ratio increases
in $y$ and decreases in $A$. These facts give enclosures for
$\xi$ and hence $a=\ell t\xi$. We need a lower bound for $I/H(p)$
and an upper bound for
\begin{equation}\label{eq:Bover}
             \frac{\whB}{2H(p)}=1-\frac I{H(p)}-a+
                      \frac{t\xi(2-z_0-z_1)}{128}.
\end{equation}

To describe \file{costLo}, set $u'=1-t$, $\Delta_0=u'-p$,
$v=p\Delta_0/(1-p)^2$, and define
\[
       D(x,y)=x\ln(x/y)-x+y,\qquad
       \phi(v)=(1+v)\ln(1+v)-v .
\]
Use continuous endpoint values for $0\ln0$. Expanding the four
relative entropy terms of \eqref{eq:split} gives
\begin{equation}\label{eq:cost}
 \frac{2I}{H(p)}
 =\xi\left[D(u',p)+2D(t,1-p)+
                  |\Delta_0|\frac{\phi(v)}{|v|}\right].
\end{equation}
Take the last ratio to be zero at zero. All three terms in brackets
are nonnegative. For fixed $p$ they decrease as $t$ moves toward
$1-p$. For the last term use convexity of $\phi$ and $\phi(0)=0$
to see that $\phi(v)/|v|$ increases with $|v|$ on either ray.
If the rectangle meets $t=1-p$ use zero. Otherwise fix the nearer
$t$ endpoint. For the two $D$ terms then take the nearer $p$
endpoint since $D(x,y)$ decreases as $y$ approaches $x$.
For the last term use the minimum of $|\Delta_0|$ and a lower
bound for $|v|$ using $p_-$, with its known sign.

The first term admits a second lower bound even at very small $p$,
\[
             \xi D(u',p)=
             \frac{\ell u'+y(u'\ln u'-u'+p)}{Z}.
\]
Bound the numerator from below and divide by an upper bound on $Z$
if positive. Use the better of the two bounds. When $p_-=0$ the
direct lower bound on a separated rectangle still uses a positive
$p$ endpoint, since the case $t_-+p_->1$ is then impossible.

\subsection{Child weights and prices}

Write $v_i=\min(p_i,1-p_i)/p$. Then
\[
 v_0=1-t,\qquad v_1=\min(1+t,1/p-1-t).
\]
Use endpoint bounds, omitting the second alternative when
$p\le1/4$. The table argument $x-\lgx v_i$ is clipped to $[1,64]$
with the upper endpoint 64 when the lower bound on $v_i$ is zero.
A constant child costs zero. To bound $w_i$ from above use
$\tfrac12(v(1-pv)/(1-p))^\alpha$ with the unfolded $v=1\mp t$.
On the left the ratio increases with $p$ and $v$. On the right
it decreases with $p$ and is a concave quadratic in $v$, so maximize
it at $p_-$ including the vertex where needed. Both ratios are at
most two.

For a lower bound on $F_i$ use
\begin{equation}\label{eq:F}
 F_i=\left(\frac{1-p}{1-pv_i}\right)^\alpha
          v_i^{1-\alpha}
          \left(1+\xi[A(pv_i)-A(p)-\ln v_i]\right).
\end{equation}
This follows from $H(p)/p=-\ln p+A(p)$. Use zero if the lower
endpoint of $v_i$ vanishes. Otherwise bound the first factor at
that lower endpoint and the minimizing $p$ endpoint, $p_+$ for
$v_i<1$ and $p_-$ otherwise. Bound the difference of the two
$A$ values from below using $pv_i\le\min(1/2,p_+v_{i,+})$.
For fixed $\xi$ the remaining expression in $a'=\ln v_i$ then has
the form $\exp((1-\alpha)a')(c-\xi a')$. Any interior stationary
point is a maximum. Use the smaller endpoint bound, choosing the
adverse $\xi$ endpoint at each and replacing a negative lower bound
by zero. These are the bounds implemented in \file{Kid}.

For each child let $z$ be the downward-rounded lower bound on
its parent's $z_i$, using $t_-p_-/(1-p_-)$ on the left and $t_-$
on the right. Write $Z'=4z/(1+z)^2$. The functions $z$, $Z'$,
$z/(1+z)$ and $\lgx(1+z(1+(1-z)/8))$ are increasing on $[0,1]$.
Use them for lower bounds in \eqref{eq:prices}, and the
two lower $z$ values in the upper bound \eqref{eq:Bover}.
The function \file{Cache::init} updates the history in the parent's
orientation and reflects the resulting history if necessary.
Multiply the upper bound on $w_i$ by an upper bound on $M_i$.
Multiply the lower bounds on $F_i$ and its products in the price
limits by a lower bound on $1/M_i$. When reciprocals occur, round
by directed integer division.

\head{Realizing the two component prices.}
For a trial $u$ use a downward bound on
$(F_i/M_i)u(z+Z')/5$ for the desired scalar price. In the order
of an unreflected left child put weight
\[
                  c(z)=\frac{4(1+z)^2-4}{3((1+z)^2+4)}
\]
on $(4v,v)$ and the remaining weight on $(v,4v)$. Indeed
$1+3c=5z/(z+Z')$ and $4-3c=5Z'/(z+Z')$ for $z>0$, and both prices
vanish for $z=0$. For an unreflected right child use $1-c$ instead,
and for a reflected right child use $c$. Enclose the weight for
this fixed lower $z$ by monotonicity in $(1+z)^2$. Use the worse
endpoint when bounding each interpolated value from above. This
bounds the combination with the common exact weight.

\subsection{An interval decision}

For each price entry use the extrema of the linear interpolant
at the two endpoints of its argument interval and every intervening
knot, as implemented by \file{Segment}. The parent uses lower bounds
and minimizes over all $g$ knots with $b,k$ fixed. Multiplication
by $\rho$ and the term $\rho b I/H(p)$ are rounded down.
For the children take the downward bounds on the scalar component
price and the two limits for $b,g$. Clip above the last grid value
and interpolate between adjacent knots, rounding the fraction
toward the smaller knot. This yields means no greater than the
three targets. The product of these convex combinations and the
ray mixture satisfies \eqref{eq:prices}. Bound the child values
from above, rounding up in every interpolation and using
\eqref{eq:Bover} for the remaining fee. No monotonicity of the
table in a price is assumed.

The alternate test \file{boundedPrice} uses $u=0$, interpolates
$b$ and tries individual $g,k$ choices. On this tail
$p_i/H(p_i)\le y_+/(\ell(1-y_+))$ since $\xx(p_i)\ge x-1$.
Use this upper bound for \eqref{eq:fee}. The alternative is tried
only for $y_+<1/300$. The code also checks that its initial
upper sentinel 16 is replaced by an actual value.

A rectangle initially has $40\cdot7=280$ pairs $b,k$. A pair is
removed only after one trial succeeds on the entire rectangle.
All remaining pairs pass to \emph{both} closed halves of a bisection.
A failure at the depth or precision limit fails the job.
Thus the order of trials, starting guesses and choice of split
axis need no mathematical justification. There are
$241\cdot5=1205$ jobs, each checking both orientations.
The recursion depth is at most 64, hence there are fewer than
$2^{65}$ rectangles per orientation. A scan at one positive step
has at most $9Q+1$ trial values, and the step is halved at most
42 times. All other loops at a rectangle are bounded by the grid
sizes and fixed series lengths. Only the grids, tables, interpolation
caches and the recursion stack per worker are needed.

\subsection{Integer enclosures and reproduction}

The primitives in \file{verify/dyadic.hpp} round outwards in units
of $1/Q$ with signed 128-bit intermediates. In particular
\file{down} and \file{quotient} round toward minus infinity also
for negative numerators. Products and quotients are checked on
narrowing. Compile with the overflow checks in \file{verify/run.sh}.
Floating point is confined to reporting times or failed trials.

For $1\le v\le2$, use $z=(v-1)/(v+1)$ and the positive log series
from the introduction through degree 29. Its remainder is at most
$2(1/3)^{31}/(31(1-1/9))<1/Q$. Powers of two reduce other logs
to this range. For $2^x$ separate the integer and fractional parts
and use the exponential series through degree 16 on $[0,\ell]$.
The remainder is at most $2/17!<1/Q$. Shift by the integer part,
using $[0,1/Q]$ when $x\le-42$. For $A(p)$ near zero keep $1-p/2$
and allow a decrease of at most $p^2/2$ by its series.
This accounts for the nonrational operations.

Run \file{bash verify/run.sh} from the project directory. It
checks the certificate digest and constants, compiles the verifier
and runs the complete domain. The full calculation gives
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\
\midrule
Slab and history pairs & 1,205\\
Rectangles visited & 2,200,567,064\\
Parent price pairs tested across rectangles & 43,701,684,832\\
Trial evaluations & 246,379,013,934\\
\bottomrule
\end{tabular}
\end{center}
Every initial price pair is covered. The required final verdict is
\file{ALL SLABS VERIFIED}. This proves Lemma~\ref{le:num}.

\subsection{A second check of the witnesses}\label{sec:second}

The supplementary program in \file{verify/second} checks the
same table with integer units of $2^{-55}$. To avoid storing a
trace of billions of rectangles, \file{relay.py} instruments a
temporary copy of the first verifier. It passes the current box,
branch decisions, successful $u$ values or uses of \eqref{eq:fee},
and the five lower price parameters for each child. These are
proposed witnesses. The second program has its own parser, domain
stack, interval calculations, table interpolation and final tests.
The two checks share the mathematical inequalities and the choices
of subdivisions.

For each job start the stack with both orientations and all 280
parent price pairs. Require an exact match to the next expected
rectangle. A pair can be discharged by a verified inequality,
or the whole rectangle by a proof that its orientation is impossible.
A split must be internal and pass the remaining set of pairs to
both children. Require an empty stack and no unpaid pair at exit.
In particular the check need not trust the list of pending pairs
maintained by the first program.

For a nonconstant child the proposed parameters are a lower $z$
as above and lower bounds for
\[
 \frac{F_i}{M_i},\quad
 \frac{F_i}{M_i}\lgx(1+z(1+(1-z)/8)),\quad
 \frac{F_i}{M_i}\frac{z+4z/(1+z)^2}{5},\quad
 \frac{F_i}{M_i}\frac{\rho z}{(1+z)\ell}.
\]
First verify $z$ and each bound. Then form combinations with
fractions rounded down to multiples of $2^{-42}$ and recompute
their costs with the finer arithmetic. The finer calculation
may therefore use the same feasible prices even when a slightly
larger price would increase the table value. For a constant child
the cost is zero, so any additional nonnegative term is safe.

The second log and exponential series use degrees 39 and 20,
respectively. Their remainders are below $2^{-55}$ by the same
bounds as before. For $p\le1/16$, truncate $A(p)$ after $p^{14}$,
allowing $p^{15}$ for the remainder. For $0<|v|<1/128$, use eight
terms of
\[
 \frac{\phi(v)}{|v|}
       =\sum_{j\ge1}\frac{(-\operatorname{sgn} v)^{j-1}|v|^j}{j(j+1)} .
\]
The remainder is nonnegative on both sides of zero. This avoids
cancellation in \eqref{eq:cost}. Elsewhere use direct evaluation.
The theorem \file{SmallRatio.lower_ratio} in \file{Lift/RatioRound.lean}
proves the bound for the eight-term integer recurrence, including
rounding toward zero in the argument. For the formal treatment
of the interval argument see Appendix~\ref{sec:coverage}.
The command \file{bash verify/second/run.sh} rechecks
$21{,}849{,}308{,}330$ successful rectangle and price-pair
witnesses.

\section{The numerical hypothesis in the Lean proof}\label{sec:formal}

The Lean proof takes as input the inequalities of
Lemma~\ref{le:num} in a slightly relaxed form. It converts the
grid entries to affine functions, rounds their values and proves
the theorem for all widths. This appendix explains the conversion
and the fixed parameters used by the formal proof. The argument
in Sections~\ref{sec:splits}--\ref{sec:all} is independent of this choice.

\subsection{The intermediate plane condition}

Put $R=2^{208}$, $\eta=2^{-3R}$, $S=16\cdot 2^{2R}$,
$q=\min(p,1-p)$ and $r_i=M_i/\rho$. In the following condition,
called \file{Tables} in \file{Lift/Planes.lean}, $p,d$ are rational,
$0\le p\le1$, $0\le d\le q$. Work in physical order, using zero
for a quotient with zero denominator.

For each history $h$ and density $p$ we need a family of planes
\[
                     a+b'C+g'd+k'_0 E_0+k'_1 E_1 .
\]
The slopes must be nonnegative, $a\ge q/2^{43}$, and at least one
plane must have all slopes zero and $a\le8$. For child $i$ use the
family at $(h_i,p_i)$. We may take finite convex combinations. We
may also replace the three nonnegative coefficients $g'_i,k'_{i0},
k'_{i1}$ by zero on adding
\[
       \min(p_i,1-p_i)\bigl(g'_i+(k'_{i0}+k'_{i1})/2\bigr)
\]
to the child intercept. These two operations can be repeated.

For every parent plane and every $d$ we require two such child
planes and a real $v\ge0$ satisfying
\begin{equation}\label{eq:formalTables}
\begin{gathered}
\begin{aligned}
 r_i b'_i &\le b'+v, &
 r_i g'_i &\le v\ell\lambda_i+k'_i z_i/(1+z_i),\\
 r_i k'_{ii} &\le v z_i, &
 r_i k'_{i,1-i} &\le v Z_i,
\end{aligned}
\\
 \displaystyle\sum_i r_i a_i+v(\whB+2\eta)
                  \le 2(a+g'd+b'I)+8/S.
\end{gathered}
\end{equation}
The component $k'_i$ on the right belongs to the parent.
All variables here have the definitions in \eqref{eq:split}
and \eqref{eq:more}. Real numbers in the library are represented
by rational Cauchy sequences modulo equality of limits. The
logarithm on positive rational arguments is given by Darboux sums.

\begin{proposition}\label{pr:prices}
The table in Appendix~\ref{sec:interval} gives such families.
\end{proposition}

\begin{proof}
At a nonconstant parent use the planes of \eqref{eq:W} with
\[
       a=P(p)U,\qquad (b',g',k'_0,k'_1)
         =\frac{P(p)}{H(p)}(b,\ell g,k_0,k_1).
\]
Convert both component indices and the state to physical order.
At $p=1/2$ use the union of the two families and at a constant
node use just the zero plane. Since $P(p)\ge q/2$ and
$2^{-42}\le U\le8$, the required intercept bounds follow.

Take the orientation that supplied the parent plane. For
$q\ge\eta$ set $v=uP(p)/(\rho H(p))$ in Lemma~\ref{le:num}.
The identity
$F_i P(p_i)/H(p_i)=P(p)/H(p)$ gives the four slope bounds.
Multiply \eqref{eq:values} by $2P(p)/\rho$ and use the parent
entry in place of the minimum over $g$. This gives the last
inequality without $2v\eta$ and $8/S$. When \eqref{eq:fee} is
used, the allowed replacement of slopes costs at most that fee
in the same units. Reflection preserves the multipliers with
indices exchanged. The missing term satisfies
\[
       2v\eta\le\frac{18\eta^\alpha}{\rho\ell}
             \le64\eta^\alpha
\]
by $H(p)\ge q\ell$, $P(p)\le q^\alpha$.
For $q<\eta$ choose the zero slopes in each child and $v=0$.
Both child minority densities are at most $2\eta$, so
$\sum_i r_i a_i\le32(2\eta)^\alpha\le64\eta^\alpha$.
Here $r_i<2$ and $I\ge0$. In both cases
$64S\eta^\alpha\le8$ since $\alpha>3/4$.
\end{proof}

\subsection{What the numerical checker supplies}

The hypothesis \file{Strip.Grid} in \file{Lift/Grid.lean} asks for
rows and exchange inequalities with specified units. Here is the precise passage
from the external calculation. Supply $P$ and $D_\ast=P/H$ on
$[0,1/2]$, taking both zero at zero. In addition to nonnegativity
and $D_\ast H=P$, the structure \file{Units} asks only for
\[
                        p\le 2P(p),\qquad P(p)^4\le p^3.
\]
Both follow from $3/4<\alpha<1$. Supply the interpolated rows
$(U,b,g,k_0,k_1)$ for each history and positive folded density.
The bounds on the entries and the row with zero prices follow
directly from the grid checks.

Use Lemma~\ref{le:num} at each rational $p,d$ and replace the
minimum over $g$ by the value for the given parent row. Use the
child combinations as given, in the parent's orientation.
With $q_i=\min(p_i,1-p_i)$, the child parameters satisfy
\[
         2w_iP(p)=P(q_i),\qquad F_iD_\ast(q_i)\le D_\ast(p).
\]
Use equality in the second relation except at a constant child,
where the row, $w_i$ and $F_i$ are zero. In the fee case put
the three waived prices equal to zero in \eqref{eq:prices} and
increase $\bar U_i$ by
$p_i(\ell\bar g_i+(\bar k_{i0}+\bar k_{i1})/2)/H(p_i)$
for a nonconstant child. Here $q_i=p_i$ since $p\le2^{-65}$. The remaining inequalities for these prices
hold by nonnegativity. Thus \file{Quote} is \eqref{eq:prices}
with the factors $M_i$ and $\ell$ cleared, while \file{Exchange}
uses twice \eqref{eq:values}, with $1/H(p)$ as an auxiliary real.

This supplies all the hypotheses. The kernel proof of
\file{Strip.tables_of_grid} now makes the conversion in
Proposition~\ref{pr:prices}, including the reflection of histories,
the optional fee, the constant cases and the uniform error.
It uses $\eta^3\le(2^{-2R-7})^4$ and $64\cdot2^{-2R-7}=8/S$,
so no fractional powers are needed in that proof. The external
part consists of the calculation in Appendix~\ref{sec:interval}
and the identification of its data with these hypotheses.

\subsection{The integer prices inside the proof}

Set $m=2^{6R}$, $D=32R$ and $r=m2^D$. At height $k\le D$ above the leaves the width
is $n=m2^k$. Store the four counts of ones at the root and of
mixed pairs at the root and its two children, using zero at missing
splits. A price $A$ is a nonnegative integer function of $k$, the
history, these four counts and a nonnegative integer $t$. The
predicate \file{LocalPrices} in \file{Lift/Local.lean} asks for
one such function subject to two conditions.

\begin{enumerate}
\item For counts between $0$ and $n$, with $l$ ones, require
\[
                 S\min(l,n-l)\le 2^{43} A,\qquad A\le9Sn.
\]
\item For $k>0$ expose just the first $j=\min(k,3)$ levels of
splits by specifying the $2^j$ counts of ones at their frontier.
Use arbitrary integer charges $t_0,t_1$ for the two children.
Use $t=\tau_{\rm root}+t_0+t_1$ for the parent, with $\tau$
defined below. Whenever the test \eqref{eq:test} below holds,
require at each history
\begin{equation}\label{eq:pays}
                  \sum_i(M_i/\rho) A_i\le A+16n ,
\end{equation}
where $A_i$ uses height $k-1$, history $h_i$, the counts in that
child and charge $t_i$.
\end{enumerate}

For finiteness the first condition restricts $t$ to $[0,c_k]$
and the second restricts $t_i$ to $[0,c_{k-1}]$, where
$c_0=0$ and $c_k=(n+1)n!+1+2c_{k-1}$. We prove the inequalities
without using the caps. A feasible set of frontier counts respects
the widths and gives a low count at most the high count at each
split. The test is false otherwise.

For each exposed split at $v$ of width $n_v$ let $p_v$ be the
entering density, $\pi_v$ its split probability on a fixed word
of that density, and put
\[
 \tau_v=1+\left\lfloor\lgx\left\lfloor(n_v+1)/\pi_v\right\rfloor
             \right\rfloor .
\]
In particular, for $n_v=2M$, $k'=n_v p_v$ and $i$ ones on the low
side, the probability includes both orders of each mixed pair,
\[
        \pi_v=\binom Mi\binom{M-i}{k'-2i}2^{k'-2i}
                  \bigg/\binom{2M}{k'}.
\]

Define $F$ by multiplying the following factors.
\begin{itemize}
\item Take $\binom n{np}2^{-nd}$ and all exposed $\pi_v$.
\item At every exposed split except the root take
$(n_v p_v+1)(n_v(1-p_v)+1)$.
\item If $j\ge2$, use on each side the right side of
\eqref{eq:joint} without $(K+1)(M-K+1)$, with $R_1$ chosen as
in Section~\ref{sec:three}. Reflect on the high side. Set missing
third-layer parameters to zero.
\end{itemize}
In this product an empty population has marked fraction zero,
and zero exponents give one. This is the function \file{scalar}
in \file{Lift/Scalar.lean}. For example, \file{Side.lean} uses
$Z/(2K-Z)=d/(1-p)$ on the low side when $K>0$.
The test, for $a=2^k$, is
\begin{equation}\label{eq:test}
 2^t\le (m+1)^a2^D F
        \prod_{v\ {\rm exposed}}2^{\tau_v}
        \prod_{v\ {\rm below}}2(n_v+1) .
\end{equation}
The last product uses all internal vertices not yet exposed.
Their widths are known, with no counts required there.

\subsection{From the numerical hypothesis to the integer prices}

Here is the argument formalized in \file{Lift/Budget.lean},
\file{Lift/Planes.lean} and \file{Lift/Envelope.lean}.
At a feasible split Section~\ref{sec:splits} gives
\[
       e^{n_v I_v}\le(n_v+1)/\pi_v<2^{\tau_v}
                   \le 2(n_v+1)/\pi_v .
\]
Thus with $C=\ell t/n$ and $C_i=2\ell t_i/n$ the charge satisfies
$2C\ge 2I+C_0+C_1$. In \eqref{eq:test} use $e^{nI}2^{t_0+t_1}$
as a lower bound on the left. On the right cancel each exposed
$\pi_v$ using the upper bound on $2^{\tau_v}$, and bound
$\binom n{np}$ by $e^{nH(p)}$. Each internal vertex costs at most
$120R$ bits in rounding and population factors, since
$2(r+1)^3\le2^{120R}$. The factor $(m+1)^a2^D$ costs at most
$71aR$ bits. Applying \eqref{eq:X} and \eqref{eq:Y} on each side
and taking logarithms as in Lemma~\ref{le:budget} gives
\[
             \frac n2(A_\ast-\whB)\le191aR\ell\le n\eta ,
\]
where $191R\le2^{3R}$. The same estimate holds with one layer
by $\whB\ge B$. Zero populations satisfy the inequality directly.

For any parent plane let $W$ be its value. Evaluate the child
planes in \eqref{eq:formalTables} at their actual arguments,
giving $W_0,W_1$. Multiplying each slope bound by its nonnegative
argument, the terms with $v$ cancel by $A_\ast\le\whB+2\eta$,
those with $b'$ by the charge bound and those with $k'_i$ by
\eqref{eq:more}. This gives
\[
                       \sum_i r_i W_i\le2W+8/S.
\]
Replacing slopes by the permitted fee can only increase the
value since $d_i\le\min(p_i,1-p_i)$ and $2E_{ij}\le d_i$.
The latter follows from $d_{ij}\le p_i+d_i$ or
$d_{ij}\le1-p_i+d_i$ on the corresponding side.

Take the least nonnegative integer $N$ such that $SW\le N$
for some original plane and put $A=nN$. The zero slopes ensure
existence. The intercept bounds give the required size bounds
even for incompatible counts, using nonnegative arguments in
\eqref{eq:more}. For the witnessing parent plane use the above
child planes. By minimality $N_i\le SW_i+1$ on every original
child plane and hence also after mixtures and fee replacements.
As $r_i<2$, this gives $\sum_i r_iN_i\le2N+12$, proving
\eqref{eq:pays} after multiplication by $n/2$.

\newpage
\subsection{Scope of the kernel checks}

Given the grid inequalities, the library proves the existence
of a fixed list at every width. We summarize the remaining
differences from the main text.

For any full profile use the sum of the $\tau_v$ as its integer
charge. The expected number of distinct frontiers is at most $F$
by the weighted representative and marked-bit arguments. Given
a frontier the remaining split probabilities multiply. Thus if
\eqref{eq:test} fails, the probability of realizing the profile
is less than $1/((m+1)^a2^D)$, by the upper bounds on $2^{\tau_v}$
below the frontier. There are at most $(m+1)^a$ profiles per
vertex, and fewer than $2^D$ internal vertices. This is the
simultaneous choice used in \file{Lift/Simultaneous.lean}.

Write $P_0=2^{23}$. Use the integer increments
\[
          654531,\quad757399,\quad860268,\quad963137,\quad1066005
\]
for low exits in state order, reversed for high exits. Each
increment $c$ satisfies $2^c\le(M_i/\rho)^{P_0}$ by repeated
squaring. Siblings' increments sum to $1720536$. Stop when the
sum reaches $(R+128)P_0$. The kernel proof in \file{Lift/Cover.lean}
gives cost per wire at most $A_0=(R+129)P_0/1720536$, Hamming
radius at most $r2^{-R-18}$ and log size at most $r2^{-R-14}$.
The adapted transfer of \cite{Image} uses $J=2^{21}$, $b=R-83$
and $t'=\lfloor(b+9)/4\rfloor$. Its coefficient is bounded by
\[
     \frac{(J+9)A_0+(J+8)\,1.79435 R+420J+2+264t'}{bJ}<6.67 .
\]
The final comparison is by integer arithmetic.

The conclusion of \file{all_widths_of_grid} in \file{Lift/GridBound.lean}
is that for some natural $C$ and each $n\ge1$ there exists one
legal list $g$ sorting every linearly ordered input, with
$100|g|\le667nm'+Cn$ for every $m'$ such that $n\le2^{m'}$.
Taking $m'=\lceil\lgx n\rceil$ gives the stated slope.
The conditional proof uses Lean 4.37.0 with its standard library.
The \file{lean} directory contains the axiom checks and instructions
for replay.

\subsection{Reading the rectangle proofs}\label{sec:coverage}

The program checks whole groups of rows at a time. Here we describe
a second entry point to the formal proof which makes this step
explicit. In \file{Lift/Coverage.lean}, \file{all_widths_of_certificate}
has the same conclusion as \file{all_widths_of_grid}. Its hypothesis
is a family of finite trees with valid bounds in their rectangles.
This makes it possible to check the mathematical use of a successful
trial without formalizing the search for one.

For one of the 280 pairs $b,k$, write $a_-,I_-$ for lower
bounds on $a,I/H(p)$ and $B_+$ for an upper bound in
\eqref{eq:Bover}. A trial supplies a common $u\in[0,9]$ and
rational numbers $L_0,L_1,V,W$ with
\[
             L_0+L_1+uB_+\le W\le \rho(V+bI_-).
\]
For every point in the box we need the parent enclosures,
$V\le U+ga_-$ for all twelve $g$ values, and the enclosures
behind the child costs $L_0,L_1$. The rational numbers are fixed
before the point and $g$ are chosen. The exact rows used to
realize the child prices can depend on the point.

The proof in \file{Lift/IntervalCost.lean} derives the lower
bound on $I/H(p)$ from the endpoint estimates in
\eqref{eq:cost}. It includes both choices for the first term,
the case of a box meeting the zero of $I$, and the signed
small-argument estimate. The proof in \file{Lift/MixtureCost.lean}
shows that using the more expensive endpoint separately at
each grid entry bounds one mixture with a common coefficient.
Given the bounds on the individual rates and weighted entries,
\file{Lift/Trial.lean} derives the exchange for the exact parent
and both children. It allows the separate fee estimate.

Finally, a tree can discard an impossible orientation, discharge
rows, bisect, or finish with no rows. Induction in
\file{Lift/Partition.lean} carries any point and any outstanding
row to a valid trial. The initial intervals cover the strip
because $-\ln p\ge\ell$ and the last one in the reciprocal
coordinate extends to at least $1/65$. We use this last chart
only for $x\ge65$, even when its rounded endpoint exceeds
$1/65$. The proof uses closed intervals and clears denominators
in the coordinate tests. There is no positive cutoff on the density.

This argument still requires bounds at every point of a box.
We next explain how the formal proof reduces these requirements
to tests at finitely many rational arguments.

\subsection{The endpoint tests}\label{sec:endpoints}

The input to \file{all_widths_of_boxes} in \file{Lift/BoxBound.lean}
is the existence of rational tables and finite trees satisfying
\file{Boxes.Checks}. The comparisons involve rational arithmetic
and logarithms of positive rationals. No field of a test requires
an inequality throughout an interval. We give the main details
of this reduction.

\head{Powers and logarithms.}
For $0<p\le1/2$ the library constructs $P(p)$ using two sequences
of positive rationals with a common limit. Their logarithms bound
$\alpha\ln(p(1-p))$ on the two sides. Adjacent rationals on
successively finer grids suffice since the logarithm preserves
order. Multiplying pairs of sequences adds the corresponding
bounds on the logarithm. This proves the needed scaling rules
without an operation taking arbitrary real powers. The decrease
of $A(p)$ follows by bounding $h(1-q)$ and $h(1)$ by tangents
at $1-p$, with weights $p$ and $q-p$ for $p\le q$.
Here $h(x)=-x\ln x$. This also gives the endpoint bounds on
$\xi$ in \file{Lift/Range.lean}.

\head{A test for the child conversion factor.}
Here is an alternative to differentiating the expression after
\eqref{eq:F}. Put $v=v_i$ with $0<v_-\le v\le v_+$.
Suppose $b>0$ bounds $(1-p)/(1-pv)$ from below, and
$D\le A(pv)-A(p)$. Put $\beta=1-\alpha$. A positive lower
estimate $f$ for $F_i$ passes if for each $s\in\{v_-,v_+\}$ we have
a positive rational $r_s$ with
\[
 \ln f\le\alpha\ln b+\beta\ln s+\ln r_s,\qquad
 r_s\le1+\xi(D-\ln s).
\]
Test the second inequality at both endpoints for $\xi$.
The program's rounded factor in parentheses at $s$ serves
as $r_s$. If either factor vanishes the lower estimate is zero.

For any positive rational $r<f/(b^\alpha v^\beta)$,
the logarithm tangent gives
\[
 r\beta(\ln v-\ln s)\le r(\ln r_s-\ln r)\le r_s-r.
\]
Thus $r\le1+\xi(D-\ln v)+(\beta r-\xi)(\ln s-\ln v)$.
Choose $s=v_-$ if $\beta r\ge\xi$, and $s=v_+$ otherwise. The
last term is nonpositive in either case. Take the supremum
over $r$ to obtain the desired estimate. In
\file{Lift/EntropyFactor.lean} the proof clears positive factors
before using rational density, so the same comparison works
directly with the ratios of $P$ and $H$.

\head{Reading the table.}
For a bound on an entry, intersect each consecutive knot
interval with the band of possible arguments. A bound at
both ends of each nonempty intersection extends to it by
affinity. The tests in \file{Lift/SegmentBound.lean} use
cross multiplication. For the two component prices
\file{Lift/KnotMix.lean} realizes the exact ray mixture and
the rational interpolation fractions chosen by the checker.
One may weight the cost before or after interpolation,
provided each intermediate bound is rounded outwards.
The tail test uses two adjacent base prices with the same
fee. A constant child uses zero throughout.

These tests imply all the pointwise hypotheses of
Appendix~\ref{sec:coverage}. The kernel proves this implication
and the resulting all-width theorem. It does not read the
actual table or run the checks on billions of rectangles.
That last part of the proof is the calculation in
Appendix~\ref{sec:interval}.

\subsection{Checks on the series evaluations}

The auxiliary results in \file{Lift/PowerSeries.lean} and its
imports verify the series bounds of Appendix~\ref{sec:interval}
over mathematical integers and rationals. We describe the
argument because the sign of the error matters when a trial
has very little slack.

If $F(b)-F(a)\le K(b-a)^2$ on every rational subinterval,
bisecting gives the same estimate with $K/2$. Iteration shows
that $F$ is nonincreasing on the rational points. This is
\file{Series.mesh}. It permits a direct proof with secant
bounds, using
\[
       x^j(y-x)\le\frac{y^{j+1}-x^{j+1}}{j+1}
                      \le y^j(y-x)\qquad (0\le x\le y)
\]
and $(b-a)/b\le\ln b-\ln a\le(b-a)/a$ for positive $a,b$.
For instance put $L(x)=\ln((1+x)/(1-x))$ on $[0,1/3]$.
The logarithm bounds with $a=(1-y)(1+x)$, $b=(1+y)(1-x)$
give
\[
    \frac{2(y-x)}{1-y^2}-16(y-x)^2
     \le L(y)-L(x)
     \le \frac{2(y-x)}{1-x^2}+16(y-x)^2 .
\]
Indeed both denominators in the log bounds are at least $1/2$
and the substitutions change them by at most $2(y-x)$.
Applying the secant bounds to the finite odd series and
to its majorant, with last term
$2x^{2m+1}/((2m+1)(8/9))$ added after $m$ terms,
gives the two enclosures by subdivision. The same proof with
consecutive powers treats $-\ln(1-x)$ and hence $A(x)$.

For the exponential let $E_n(x)=\sum_{j=0}^n x^j/j!$ and
$G_n(x)=E_n(x)+2x^{n+1}/(n+1)!$. The monomial inequalities give
\[
 E_n(y)-E_n(x)\le(y-x)E_n(y),\qquad
 G_n(y)-G_n(x)\ge(y-x)G_n(x)
\]
for $n\ge1$ and $0\le x\le y\le3/4$. Applying the log bounds
and subdivision gives $\ln E_n(x)\le x\le\ln G_n(x)$.

The proofs track the lower and upper integers in the direct
and Horner recurrences, including rounding at every step.
They give, in particular, the following enclosing numerators
for $\ell$ at the two scales.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Scale & Lower & Upper\\
\midrule
$2^{42}$ & $3\,048\,493\,539\,136$ & $3\,048\,493\,539\,167$\\
$2^{55}$ & $24\,973\,259\,072\,661\,434$ & $24\,973\,259\,072\,661\,440$\\
\bottomrule
\end{tabular}
\end{center}
These are lemmas about the formulas. They leave the correspondence
to the executable code, the machine integer ranges and the full
table verification outside the kernel.

\end{document}